\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={The Franel critical polynomial and an extension of the Gauss–Manin connection},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[The Franel critical polynomial]{The Franel critical polynomial and an extension of the Gauss--Manin connection}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We give a uniform formula for the polynomial that governs the third digit of the Franel congruence. The part arising from the inhomogeneous term is given by three relative integrals associated with a single family of elliptic curves. We recover the coefficient of the homogeneous solution from a dilogarithm and show that it admits cyclotomic interpolation. We derive a convolution formula for the third digit of the solutions to the inhomogeneous equations. We extend the cancellation among three centers of expansion to other moment integrals in a form that also covers inert primes.
\end{abstract}
\maketitle
\markbox{\textbf{Scope.} We obtain a reduction of coefficients of periods in characteristic zero. A canonical Frobenius value on the fiber of a fixed orbit remains to be identified. Whether there are infinitely many exceptional primes for that orbit also remains open.}

\section{From the orbit to the critical value}
In \cite{PG01,PG02} we chose a branch of null orbits in Reissner--Nordström spacetime with a torsion relation on the curve governing radial motion. Two rational parameters on this branch are $d=-16/5$ and $d=-81/10$. Fixing $d$ fixes the geometry. Reduction modulo a prime is a subsequent arithmetic operation. The prime does not represent an orbital frequency.

Let $p\ge5$ be a prime, $h=(p-1)/2$ and $\Delta(x)=x(x-4)(x-36)$. Fix $d\in\Zp$ with $\Delta(d)$ a unit and write $\epsilon=(\frac dp)$. We evaluate quadratic symbols on $\Zp^\times$ after reduction and lift them to $\{\pm1\}$. For $r\in\{0,4,36\}$, in that order, set
\[
 (a_r,b_r,c_r)=(10,3,9),\ (7,2,-8),\ (-17,-6,72).
\]
Define $U_{r,0}=1$, $U_{r,1}=b_r$ and $W_{r,0}=0$, $W_{r,1}=1$. Both sequences satisfy, for $n\ge2$,
\[
 n^2 V_n=(a_r n(n-1)+b_r)V_{n-1}-c_r(n-1)^2 V_{n-2}.
 \tag{1}
\]
Thus $U_{4,n}=\sum_k\binom nk^3$ and $U_{r,n}=\sum_{j=0}^n\binom nj(1-r/4)^{n-j}U_{4,j}$. Define
\[
 F_r(d)=\sum_{n=0}^{p-1}\binom{2n}n\frac{U_{r,n}}{(d-r)^n},\quad
 T_r=\left(\frac{d(d-r)}p\right)F_r,\quad \lambda=(8,-9,1).
\]
The quantity $\mathcal C_p(d)=\sum_r\lambda_r(d-r)T_r$ is divisible by $p^2$ according to \cite{PG02,PG06}. We use the term \emph{exceptional} for $p$ at $d$ if $C_p(d)=\mathcal C_p(d)/p^2\bmod p$ is zero. Replacing $d$ by $d+py$ can change the answer.

\section{The contribution of a fixed connection}
For an indeterminate $x$ let
\[
 \mathcal L=\Delta\partial_x^3+\tfrac32\Delta'\partial_x^2+
 (13x/4-42)\partial_x+\tfrac18,\qquad
 \mathcal H(x)=\sum_{n=0}^h\binom{2n}n U_{0,n}x^{h-n}.
\]
Let $\chi_0=\chi_{36}=(\frac{-3}{p})$, $\chi_4=1$ and $\kappa_p=4\sum_{1\le j\le\lfloor p/3\rfloor}j^{-2}\bmod p$. Recall from \cite[\S\S{}11--14]{PG02} the normalization of the critical polynomial,
\[
 P_p=P_{0,p}+\kappa_p\mathcal H,\quad \deg P_{0,p}<h,\qquad
 \mathcal L P_{0,p}=-288\sum_r\chi_r(x-r)^{h-1} \quad\text{in }\Fp[x].
 \tag{2}
\]
The diagonal entry of $\mathcal L$ on $x^j$ is $(j+1/2)^3$, which is invertible for $0\le j<h$. The only freedom in degree $\le h$ comes from the monic homogeneous solution $\mathcal H$. For $x=\bar d$ and $H=\epsilon\mathcal H(x)\ne0$, the result of \cite{PG02} is
\[
 \frac{\mathcal C_p(d+py)}{p^2}
 \equiv\epsilon P_p(x)+\frac{432 H}{\Delta(x)}(y+\xi_p(d))^2\pmod p.
 \tag{3}
\]
Here $\xi_p(d)=B/(2A)$, where $A=432H/\Delta(x)$ and $B=\frac{3}{2p}\sum_r\lambda_r T_r(d)\bmod p$. In particular, $P_p$ vanishes at the reduction of the chosen parameter precisely when the value at the vertex is zero. For the fixed orbit we must evaluate at $y=0$.

\begin{thm}
With $t_r=x-r$ let
\[
 V_r=144\sum_{n\ge1}\binom{2n}n W_{r,n}\,t_r^{-n-1/2}.
\]
Then $\mathcal L V_r=-288t_r^{-3/2}$ in characteristic zero and
\[
 P_{0,p}(x)=\sum_r\chi_r[t_r^{p/2} V_r]_{\rm pol}\bmod p,
 \tag{4}
\]
where we take the polynomial part at infinity.
\end{thm}
\begin{proof}
On substituting $\Delta=t_r^3-4a_rt_r^2+16c_rt_r$ into the operator, (1) annihilates all coefficients from the second onward. The first is $288(-1)^3$. In the product with $t_r^{p/2}$, every positive-order derivative of this factor contributes a multiple of $p$. Only $n\le h$ enter the nonnegative degrees, with denominators coprime to $p$ by (1). The operator does not increase degrees on integral powers of $t_r$. Indeed, its coefficients of order $j$ have degree at most $j$. We may project to nonnegative degrees first, avoiding any reduction of the tail with unbounded denominators. This gives (2), which characterizes the particular solution.
\end{proof}
We may treat the three source terms as variables $q_r$ with $t_r q'_r=-3q_r/2$ and $\mathcal L Y=-288\sum q_r$. In coordinates $(Y,Y',Y'',q_0,q_4,q_{36})$ we obtain a connection of rank six over $\mathbb Q[x,1/\Delta]$. The kernel of projection onto the last three coordinates is the homogeneous system. The geometric interpretation requires a base change.

\section{A relative integral for the family of level six}
Write $D=z(1-z)(1-9z)$ and
\[
 R_0=1-9z^2,\qquad R_4=1-2z+9z^2,\qquad R_{36}=1-18z+9z^2 .
\]
In this section primes on functions of $z$ denote derivatives with respect to $z$. On the cover $x=R_0^2/D$ we have $x-r=R_r^2/D$ and $x'=-R_0R_4R_{36}/D^2$. We use the branch $\sqrt{x-r}=R_r/\sqrt D$ near $z=0$. In the family
\[
 E_z:\quad w^2=(-z+(1-z)y)(-z+(1-5z)y-4zy^2)
\]
the periods of $\omega=dy/w$ satisfy $(D A')'+(9z-3)A=0$. To check this, applying the operator to $\omega$ with $y$ fixed gives $d_y(M/w^3)$, with
\begin{align*}
 M={}&-z(3z-1)y+(-18z^2+5z-1)y^2\\
 &+(-27z^2-2z+1)y^3-2(6z^2+3z-1)y^4 .
\end{align*}
Let $\mathcal S$ be the monic symmetric square of this second-order equation. For $\{r,j,k\}=\{0,4,36\}$ write $f_r=R_jR_k/R_r^2$, $G_r=V_r(x(z))/\sqrt D$. With $a=D'/D$ and $b=(9z-3)/D$ we have
\[
 \mathcal S=\partial_z^3+3a\partial_z^2+(a'+2a^2+4b)\partial_z+2b'+4ab .
\]
This is the equation obtained by differentiating products of two solutions. By the chain rule,
\[
 \mathcal L(\sqrt D\,G)=\frac{\Delta\sqrt D}{(x')^3}\mathcal S G,\qquad
 \mathcal S G_r=\frac{288}{D^2} f_r .
\]
Let $A,B$ be solutions of the second-order equation normalized by $A(0)=1$, $B=A\log z+O(z)$ with $AB'-A'B=1/D$. Then
\[
 \boxed{G_r(z)=144\int_0^z f_r(s)
 [A(s)B(z)-B(s)A(z)]^2\,ds.} \tag{5}
\]
The kernel and its first derivative vanish at the upper endpoint. Its second derivative there is $2/D^2$. Under the substitution $s=zu$ the terms in $\log z$ cancel. On a small disk the resulting integrand is bounded, for $0<u<1$, by a constant times $1+\log^2u$. Termwise integration gives an analytic solution with leading term $144z\int_0^1\log^2u\,du=288z$. Uniqueness of the analytic solution with value zero gives (5).

\textbf{The extension does not split.} Let $\mathscr V=\operatorname{Sym}^2 H^1_{\rm dR}(E/S)$ on the smooth open set obtained by removing the zeros of the $R_r$. The connection on $\mathscr V\oplus\mathcal O$ is
\[
 (v,t)\longmapsto(\nabla v-144t\,f_r\,\omega^2\,dz/c^2,dt),\quad
 c=D\langle\omega,\nabla_z\omega\rangle\in\mathbb Q^\times .
\]
The second-order equation implies that $c$ is constant, and variation of the invariant $j$ gives $c\ne0$. We normalize the symmetric pairing by $\langle v^2,w^2\rangle=\langle v,w\rangle^2$. Identifying the fibers by horizontal transport, the function $\langle\omega(s),\omega(z)\rangle$ satisfies the homogeneous equation in $z$ and at $z=s$ has value zero and derivative $c/D(s)$. It is therefore $c[A(s)B(z)-B(s)A(z)]$. Variation of parameters in this connection, followed by pairing with $\omega(z)^2$, gives exactly (5). At a root of $R_r$ the family remains smooth. In a horizontal basis the residue of $f_r\omega^2\,dz$ has a component along $\omega\nabla_z\omega$ equal to twice the coefficient of the double pole of $f_r$, which is nonzero. An algebraic section splitting the extension would give a meromorphic primitive in this basis, which the nonzero residue rules out. The supports for the three indices are disjoint, so the three classes are linearly independent over the constants.

\section{A single coefficient extraction for the entire polynomial}
Consider the following series, independent of the prime,
\[
 J_r(t)=144\sum_{n\ge1}\binom{2n}nW_{r,n}t^{2n},\qquad
 F(t)=\sum_{n\ge0}\binom{2n}nU_{0,n}t^{2n},\qquad
 B_r(t,d)=\frac{J_r(t)}{1-(d-r)t^2}.
\]
Here $V_r(r+t^{-2})=tJ_r(t)$. Let $\operatorname{Li}_2(v)=\sum_{n\ge1} v^n/n^2$.

\begin{thm}
The bivariate series
\[
 \mathcal K_d(t,u)=
 \frac{B_0(t,d)+B_{36}(t,d)}{1+3u^2}
 +\frac{B_4(t,d)}{1-u^2}
 +\frac{4F(t)}{1-dt^2}\frac{\operatorname{Li}_2(u^3)}{1-u}
\]
satisfies in $\Fp[d]$
\[
 \boxed{P_p(d)\equiv[t^{p-1}u^{p-1}]\mathcal K_d(t,u)\pmod p.} \tag{6}
\]
\end{thm}
\begin{proof}
The coefficient of $t^{p-1}$ in $B_r$ is the summand of (4) without $\chi_r$. The first two fractions contribute $(-3)^h$ and $1$ in $u^{p-1}$. By Euler's criterion these are the signs in (4). The last fraction contributes the product $\mathcal H(d)\kappa_p$. All denominators used are units.
\end{proof}

\textbf{The type of period obtained.} The coefficient extraction is an iterated local residue of $\mathcal K_d(t,u)\,dt\,du\allowbreak/(t^pu^p)$ at the origin. The series define $p$-adic germs of positive radius, since $(n!)^2 W_{r,n}$ is an integer by (1). An equivalent formulation that retains the geometry of the cusp is
\[
 D^h P_p(x(z))\equiv
 \kappa_p A(z)^2+\sum_r\chi_r G_r(z)\pmod{p,z^{h+1}} .
\]
Indeed, $D^h t_r^{p/2}\sqrt D=R_r^p\equiv1$ through that order. For the homogeneous part we use $x^{-1/2}F(x^{-1/2})=\sqrt D\,A^2$, a consequence of the equation and the leading term.

\markbox{In (6) we first extract the coefficient and then reduce it. The identity recovers a coefficient of relative periods and a dilogarithmic term. Identifying it with a canonical Frobenius entry would require constructing an integral structure, fixing the normalization at the cusp and comparing its value on the fiber with (6), including the multiple of $\mathcal H$.}

The calculation in \cite{PG09} provides a formal normalization at the cusp. Passing from this normalization to a fixed fiber still requires a further comparison.

\section{Iwasawa theory and the problem of varying the prime}
Let $\psi=\chi_{-3}$, $\eta=\psi(p)$ and $\vartheta_p=\psi\omega_p^{-1}$, with $\omega_p$ denoting the Teichmüller character. The interpolation of \cite{iwa} gives, for every $s\ge1$,
\[
 4\eta^s\!\!\sum_{\substack{1\le j\le\lfloor p^s/3\rfloor\\p\nmid j}}\frac1{j^2}
 \equiv18L_p(2,\vartheta_p)\pmod{p^s}.
\]
In particular $\kappa_p\equiv18\eta L_p(2,\vartheta_p)\bmod p$. A proof by Faulhaber's formula and interpolation including the Euler factor appears in \cite[\S{}7]{PG10}. Combining this identity with (3) in the ordinary case gives
\[
 \boxed{\frac{C_p(d)}{H}=
 18\eta L_p(2,\vartheta_p)+\frac{P_{0,p}(x)}{\mathcal H(x)}
 +\frac{432}{\Delta(x)}\xi_p(d)^2\quad\text{in }\Fp.} \tag{7}
\]
The three summands separate the dependence on the character, the family and the choice of lifting digit. The formula for the tower interpolates the first summand. The deformation in \cite{PG10} also includes the companion solutions. From the second digit onward this deformation depends on the chosen lift.

\textbf{Two tests that distinguish the hypotheses.} Among the primes studied up to $10^6$ in \cite{PG02} we found the following ordinary exceptions. The table gives the value of the term common to the two orbits.
\begin{center}
\begin{tabular}{lrrrrr}\toprule
$p$ & 13&79&1303&5189&6529\\
$\kappa_p$ &1&8&688&2046&1219\\\bottomrule
\end{tabular}
\end{center}
Conversely, $\kappa_{205129}=0$ and neither orbit is exceptional. This prime was already known in connection with $B_{p-2}(1/3)$ \cite{sun}. We can remove the common part by subtracting the two quotients in (7). Among the $78\,212$ primes ordinary for both orbits, only the prime $59$ gives equal quotients. Both equal $16$ modulo $59$. Without computing $\mathcal C$, using the sums to precision $p^2$ and (2), we obtain $(\mathcal H,P_{0,p},\xi)=(33,44,8),(36,57,35)$. In both cases the two variable terms in (7) add up to $-6$. We recover $22-6=16$.

\textbf{The case $H=0$ has its own criterion.} By \cite{PG02}, for an admissible supersingular class, $\mathcal H''(x)\ne0$ and the necessary and sufficient condition is
\[
 \Delta(x)\mathcal H''(x)P_{0,p}(x)=-864 \quad\text{in }\Fp .
\]
Here $\kappa_p$ disappears. Elkies's theorem \cite{elk} on the infinitude of supersingular primes for the auxiliary curves of these two orbits defined over the rationals leaves this additional equality to be proved.

\textbf{The obstacle to varying the prime.} Iwasawa theory controls variation in weight or level with $p$ fixed. In (7) the prime, the branch and the prescribed value all change at once. A probability of order $1/p$ of attaining the prescribed value would suggest growth of order $\log\log X$ in the ordinary case. A distribution result at that precision is still needed. Neither the data nor equidistribution at a fixed scale implies it.

\section{A supercongruence for the companion solution}
Suppressing the subscript $r$, the Casoratian of (1) gives
\[
 n^2(W_n U_{n-1}-U_nW_{n-1})=c_r^{\,n-1}.
\]
Since $U_{r,p-1}\equiv\chi_r\bmod p$ by \cite[\S{}14]{PG02}, we obtain $p^2 W_{r,p}\equiv\chi_r\bmod p$. In particular $v_p(W_{r,p})=-2$. The coefficient of $t^{2p}$ in $J_r$ also has valuation $-2$, a concrete obstacle to reducing the entire series without modifying it.

\textbf{The Franel case.} For $p\ge5$, the Franel theorem of \cite[\S{}2]{PG08} gives
\[
  p^2 W_{4,p}\equiv1\pmod{p^3},\qquad W_{4,p-1}\equiv0\pmod p. \tag{8}
\]
We recall how to deduce the second residue from the first. With $x_k=(-1)^k\binom{p-1}k$, $L(y)=\sum_{k=0}^{p-1}(-1)^k y_k$ and $m=L(x)=2^{p-1}$, we have $L(1)=1$ and $L(x^2)\equiv m^2\bmod p^3$ by Vandermonde's identity and Morley's congruence. Each $x_k-m$ is a multiple of $p$, so $L((x-m)^3)\equiv0\bmod p^3$ implies $U_{4,p-1}=L(x^3)\equiv8^{p-1}\bmod p^3$. The Casoratian and $U_{4,p}\equiv2\bmod p$ give
\[
  p^2W_{4,p}\equiv 1+2p^2W_{4,p-1}\pmod{p^3}.
\]
The first congruence in (8) also follows from the descent of masses in \cite[\S{}5]{PG10} with $m=s=1$. In what follows we use the symbol $W_{r,n}$ with the initial data in (1).

\section{Comparison of the three corrections}
Write $E_r=(\chi_r p^2W_{r,p}-1)\bmod p^3$. The table summarizes the results of \cite{PG08}, which are independent of the coefficient extraction in \S{}4. In the notation of that paper, $S_3=\kappa_p/4$ and the centers $0,4,36$ correspond to C, A, F respectively.
\begin{center}
\begin{tabular}{clll}\toprule
$r$&$E_r\bmod p^3$&Row in \cite{PG08}&Primes checked\\\midrule
$0$&$p^2\kappa_p/12$&C&$41\,536$\\
$4$&$0$&A&$41\,536$\\
$36$&$5p^2\kappa_p/24$&F&$41\,536$\\\bottomrule
\end{tabular}
\end{center}
The interval includes every prime $5\le p\le500\,000$. In particular, the combination $2E_{36}-5E_0$ vanishes modulo $p^3$ without computing any harmonic sum. At $205129$ all three residues vanish.

\textbf{Why the second solution matters.} The binomial transforms relate the $U_{r,n}$, but the $W_{r,n}$ solve an inhomogeneous equation. Changing the center shifts the source term. The distinction between deforming a recurrence and deforming a finite sum also arises in the study of logarithmic columns \cite{log}. The congruences in this table concern the singular index $p$ of the second solution.

\textbf{Precision control.} For (8) and the table we compute $(n!)^2W_{r,n}$ without division and invert $((p-1)!)^2$ at the end. The certificate checks the telescoping identity of \cite[\S{}2]{PG08} and the determinant at consecutive indices.

\subsection{The third digit as an Eisenstein convolution}
All three rows share a provable gain in precision. This reduction starts from Zagier's Eichler integral for row $r=0$ \cite[\S{}6]{zag}. For $\psi=\chi_{-3}$ let
\[
 A_n=\sum_{d\mid n}\psi(n/d)d^2,\qquad B_n=\sum_{d\mid n}\psi(d)d^2,\qquad
 A(q)=\sum_{n\ge1}A_n q^n,\quad B(q)=\sum_{n\ge1}B_n q^n.
\]
The letters $A,B$ are local to this section. Define
\begin{align*}
 M(q)&=1-B(q)-8B(q^2)=\sum_{j\ge0}m_j q^j,\\
 (g_0,g_4,g_{36})&=(A(q)-8A(q^2),\,B(q)-B(q^2),\,A(q)+A(q^2)),\\
 c_{r,n}^*&=[q^n]g_r(q).
\end{align*}

\begin{thm}
For $r=0,4,36$ and $p\ge5$ we have
\[
 p^2W_{r,p}\equiv c_{r,p}^*+
 p^2\sum_{n=1}^{p-1}\frac{c_{r,n}^*\,m_{p-n}}{n^2}\pmod{p^3}. \tag{9a}
\]
In particular, $\chi_r p^2 W_{r,p}\equiv1\bmod p^2$ in all three rows.
\end{thm}
\begin{proof}
Let $t=q-4q^2+10q^3+\cdots$ be the parameter in Zagier's row C \cite[\S{}8.7]{beu}, $z_r=t/(1-rt/4)$, $\Theta_r=\sum U_{r,n}z_r^n=(1-rt/4)\Theta_0$. With $\delta=q\,d/dq$ and $f_r(z)=1-a_r z+c_r z^2$, the Wronskian of the moment equation gives $\delta z_r/z_r=f_r(z_r)\Theta_r^2$. Indeed, the ratio of solutions is $\log q$ with that leading term. Thus
\[
 \Theta_r\,\delta z_r/z_r=f_r(z_r)\Theta_r^3=f_0(t)\Theta_0^3=M,
 \qquad z_r M=g_r .
\]
For the last two modular identifications, $f_0(t)\Theta_0^3$ vanishes at the three cusps with $t=1,1/9,\infty$, so we can multiply it by $z_r$ without introducing poles. These forms have weight three and character $\psi$ on $\Gamma_0(6)$. On the right, $A$ and $B-1/9$ are the two Eisenstein series of level three with that character. By the Sturm bound it suffices to compare terms through degree three. The expansions are $M=1-q-5q^2-q^3+\cdots$ and $g_r=q+(-5,-4,4)_r q^2+(9,1,9)_r q^3+\cdots$.

Let $w_r=\sum W_{r,n}z_r^n$. By (1) the moment equation applied to $w_r$ has source term $z_r$ in the normalization with $\theta=z_r\partial_{z_r}$ and principal part $\theta f_r\theta$. Variation of parameters gives $\delta^2(w_r/\Theta_r)=z_r M$. Extracting coefficients by residues,
\[
 W_{r,p}=[q^p]\left(\frac q{z_r}\right)^p M(q)
 \sum_{n\ge1}\frac{c_{r,n}^*}{n^2}q^n .
\]
The factor raised to $p$ equals $1\bmod (p,q^p)$ and has constant term one. Separating $n=p$ gives (9a). The three Fourier coefficients at index $p$ are $(\eta+p^2,1+\eta p^2,\eta+p^2)$ with $\eta=\psi(p)$.
\end{proof}

\section{Three moment integrals}
Let $\operatorname{CT}$ denote the constant term in $X,Y$. For a Laurent polynomial $\Lambda$, consider near $x=\infty$ the branch
\[
 \Pi_\Lambda(x)=\frac{1}{(2\pi i)^2}\int_{|X|=|Y|=1}
 \frac{dX}{X}\frac{dY}{Y}\frac1{\sqrt{x-4\Lambda(X,Y)}}.
\]
The next three choices yield Zagier sequences. Hereafter $a,b,c$ are the parameters of the recurrence in the corresponding row.
\begin{center}
\begin{tabular}{clc}\toprule
 & $\Lambda$ & $(a,b,c)$\\\midrule
B & $3-X-Y-1/(XY)$ & $(9,3,27)$\\
D & $(1+X)(1+Y)(1+X+Y)/(XY)$ & $(11,3,-1)$\\
E & $4+(X+X^{-1})(Y+Y^{-1})$ & $(12,4,32)$\\\bottomrule
\end{tabular}
\end{center}
In B the moments are $\sum_j(-1)^j3^{n-3j}n!/((n-3j)!\,j!^3)$ with $3j\le n$. In D, writing $1+X+Y=(1+X)+Y$, the moments are the Apéry numbers $\sum_j\binom nj^2\binom{n+j}j$. In E the angular variables give $4+4\cos\alpha\cos\beta$, equivalent to $4+2\cos u+2\cos v$ via a covering of the torus. This is the square lattice.

Let $\Delta=x(x^2-4ax+16c)$, let $\mathcal R=\{0,u,v\}$ be its roots and let $U_{r,n}=\operatorname{CT}(\Lambda-r/4)^n$. The expansion of $\Pi_\Lambda$ in terms of $(x-r)^{-1}$ is
\[
 Y^\infty=(x-r)^{-1/2}\sum_{n\ge0}\binom{2n}n U_{r,n}(x-r)^{-n}.
\]
The known recurrences at $r=0$ \cite{beu} translate to (1) with
\[
 a_r=a-3r/4,\quad b_r=b-r/4,\quad
 c_r=c-2a(r/4)+3(r/4)^2 .
\]
Indeed, for $k=r/4$ the moment series transforms into $(1+kz)^{-1}\sum U_{0,n}(z/(1+kz))^n$. Substitution in the second-order equation gives these parameters, since $k(k^2-ak+c)=0$.

\textbf{A useful hypergeometric reduction.} In E take $u=16$, $v=32$. About $16$ the odd moments vanish and $U_{16,2j}=\binom{2j}j^2$. Hence
\[
 \sqrt{x-16}\,\Pi_E(x)=
 \sum_{j\ge0}\frac{(4j)!}{j!^4(x-16)^{2j}}
 ={}_3F_2\left(\frac14,\frac12,\frac34\,;\,1,1\,;\,\frac{256}{(x-16)^2}\right).
\]
The same integral allows us to compare a factorial series of K3 type with the two series at the endpoints. The family of integrals is known. We study the precision of the simultaneous comparison at three centers.

\section{A law that includes inert primes}
Take $p\ge5$, $p\nmid c(a^2-4c)$. We work in $\Zp$ if the roots split and in the ring of integers of the unramified quadratic extension otherwise. We denote the Frobenius on coefficients by $\phi$. For $d\in\Zp$ with $\Delta(d)$ a unit, set again $\epsilon=(\frac dp)$ and define
\[
 \theta_r^2=\frac{d-\phi r}{d-r},\qquad
 \theta_r\equiv(d-r)^h\bmod p,\qquad
 T_r=\epsilon\theta_r\sum_{n<p}\binom{2n}n\frac{U_{r,n}}{(d-r)^n}.
\]
The root exists and is unique by Hensel's lemma. For centers rational over $\Zp$ we recover the sign of \S{}1. We order the vector indices as $(0,u,v)$. We use $\lambda=(u-v,v,-u)$ in B and D, and $(1,-2,1)$ in E. Write $\mu_r=\phi(\lambda_r)$,
\[
 \mathcal C(d)=\sum_{r\in\mathcal R}\mu_r(d-\phi r)T_r,\qquad
 H=T_0\bmod p,\quad J(x)=\sum_r\frac{\mu_r}{x-\phi r}.
\]
In the inert case conjugation changes the sign of $\mathcal C$. To work over $\Zp$ one can divide by $u-v$, a unit that also changes sign. In particular the divisibility statements are understood in the unramified ring of integers before this descent.

\begin{thm}
In all three rows $\mathcal C(d)\equiv0\bmod p^2$. For every $y\in\Zp$ we have
\[
 \frac{\mathcal C(d+py)}{p^2}\equiv
 \frac{\mathcal C(d)}{p^2}+
 \frac{3y}{2p}\sum_r\mu_r T_r(d)+\frac38 HJ(d)y^2\pmod p. \tag{10}
\]
\end{thm}
\begin{proof}
We shall use the vanishing of the boundary term $\sum\mu_r U_{r,p}\equiv0\bmod p^2$. In E it holds exactly by symmetry of the moments about $16$. For B and D we prove it in \S{}10. Set $t_r=x-r$, $s_r=x^p-\phi r$, let $F_r$ denote the unsigned truncated sum, and put $Y_r=t_r^{-1/2}F_r$,
\[
 Q_r=\sqrt{s_r}\,Y_r=t_r^h F_r(1+(s_r-t_r^p)/t_r^p)^{1/2}.
\]
The expression on the right is integral in the $p$-adic completion with $\Delta$ inverted. Modulo $p$, all the $Q_r$ equal $\mathcal H=\operatorname{CT}(x-4\Lambda)^h$ by the binomial theorem. The recurrence gives
\[
 \left(\Delta\partial^3+\tfrac32\Delta'\partial^2+
 (13x/4-3a-4b)\partial+\tfrac18\right)Y_r\equiv0\bmod p^2 .
\]
The two boundary terms contain, respectively, $p^3\binom{2p}pU_{r,p}$ and a multiple of $p\binom{2p-2}{p-1}U_{r,p-1}$, with the remaining factors integral.

Let $W=\sum\mu_r s_r Q_r$, $S=\sum\mu_r Q_r$. Modulo $p^2$,
\[
 s_r Q_r\equiv(t_r^p+\tfrac32(s_r-t_r^p))t_r^h F_r .
\]
In $t_r^hF_r$ the terms with negative exponents have coefficients divisible by $p$ and pole order at most $h$. Thus $W$ is polynomial modulo $p^2$. By the Leibniz rule the preceding operator annihilates $W$ modulo $p^2$. Indeed, the positive-order derivatives of $s_r^{3/2}$ equal $\frac32\sqrt{s_r}\,\partial^j(x^p)$ to this precision, and $\sqrt{s_r}\partial^kY_r\equiv\partial^k\mathcal H\bmod p$. The sum cancels because $\sum\mu_r=0$.

At infinity, $Y^\infty\sum\mu_r s_r^{3/2}$ contains only negative exponents, since $\sum\mu_r=\sum\mu_r\phi r=0$. Removing the tails gives degree $\le h$ and leading coefficient $-\binom{2p}p\sum\mu_r U_{r,p}$, which is zero modulo $p^2$. The diagonal entry $(j+1/2)^3$ is a unit for $j<h$. Descending in degree gives $W\equiv0\bmod p^2$ as a function. We also have $S\equiv0\bmod p$.

On the disk in question, put $\tau=x-x^p$ for arguments in the residue class of $d$. There $T_r=\epsilon Q_r(1+\tau/s_r)^{1/2}$. Then
\[
 \epsilon\mathcal C\equiv W+\tfrac32\tau S+\tfrac38\tau^2\mathcal H J\bmod p^3.
\]
The functions $W/p^2,S/p$ are constant modulo $p$ on the disk and $\tau(d+py)\equiv\tau(d)+py\bmod p^2$. Evaluating at $x=d+py$ gives $s_r(x)\equiv d-\phi r\bmod p$, so we may evaluate $J$ at $d$ in the quadratic term. Finally $\epsilon\sum\mu_r T_r\equiv S+\tau\mathcal H J/2\bmod p^2$. Substitution gives (10).
\end{proof}

\section{Boundary terms in B and D}
\begin{lem}
For B and D, with the primes of \S{}9, we have
\[
 U_{r,p}\equiv b-\phi r/4\pmod{p^2}.
\]
\end{lem}
\begin{proof}
We give the modular argument in detail to specify where $\phi$ enters. We use Beukers's parametrizations \cite[\S\S{}8.6 and 8.8]{beu} with a sign change in B. For $q=e^{2\pi i\tau}$ write $\Theta=\sum U_{0,n}t^n$ and
\[
 \begin{array}{ll}
 {\rm B}:& \Gamma_0(9),\quad t=-(\eta(9\tau)/\eta(\tau))^3,\\
 {\rm D}:& \Gamma_1(5),\quad t=q\prod_{n\ge1}(1-q^n)^{5(\frac n5)} .
 \end{array}
\]
Here $\eta(\tau)$ is the Dedekind eta function. In both cases $t$ is a coordinate on the modular curve of genus zero. The weight-one form $\Theta$ has character $\chi_{-3}$ in B and is modular on $\Gamma_1(5)$ in D. It has a single simple zero at the pole of $t$.

We recall how to verify the required cusp data. The modular products have no zeros in the upper half-plane. In B the eta quotient gives the simple pole at the cusp $0$. In D the Rogers--Ramanujan product formula or the transformation law for Siegel units gives orders $+1,-1$ at the two cusps $A/C$ with $5\mid C$, distinguished by $\pm A$, and order zero at the other two. Indeed, the order at the first two is
\[
 \tfrac{25}{2}\big(B_2(\{A/5\})-B_2(\{2A/5\})\big)
\]
with $B_2(x)=x^2-x+1/6$ and fractional part $\{\cdot\}$. At the remaining cusps both Siegel factors have the same order. In both rows the valence formula gives degree one in weight one. The moment equation has singularities at $0,\infty$ and the roots of $1-at+ct^2$. At a cusp the ratio of two solutions has parabolic monodromy, so the four cusps give precisely these values. At $t=\infty$ the exponents are $1,1$, which locates the zero of $\Theta$.

For $k=r/4$ write $z_r=t/(1-kt)$ and $\Theta_r=(1-kt)\Theta=\sum U_{r,n}z_r^n$. The simple zero has moved to the pole of $z_r$. On the subgroup $\Gamma\cap\Gamma_0(p)$ consider the function
\[
 g(\tau)=\Theta_r(\tau)/\Theta_{\phi r}(p\tau).
\]
The quotient has trivial character. The trace to $\Gamma$ is a sum of $p+1$ branches. Above a cusp on the base there is one branch with $p\mid C$ and target parameter of order $p$, and there are $p$ branches with $p\nmid C$ and relative order $1/p$. This follows by reducing the matrix of determinant $p$ to triangular form in cusp coordinates. The widths are unchanged on multiplying or dividing $C$ by $p$. The latter branches have poles of order at most $1/p$ in the base parameter. The branch of relative order $p$ is unique and stays fixed on going once around the origin in the base parameter. The other branches are permuted, so their sum has integral orders. Since its pole order is bounded by $1/p<1$, the sum is regular.

The first branch takes $A/C$ to $A/(C/p)$. In B the cusps whose denominator is divisible by $3$ exactly once are distinguished by $AC/3\bmod3$. In D those with $5\nmid C$ are distinguished by $\pm C\bmod5$. In both rows the permutation exchanges the two quadratic values precisely in the inert case, by reciprocity for $-3$ and $5$. The branch of relative order $p$ fixes the values zero and infinity. In D we distinguish here the action $A/C\mapsto A/(C/p)$ from the action of the diamond operators on the numerator at the cusps with $5\mid C$. Thus the only possible pole of the trace is $z_r=\infty$, of order at most $p-1$ because of the zero of the numerator. The trace is a polynomial in $z_r$ of degree $\le p-1$.

At the cusp of the expansion in $q$ the remaining branches have the form
\[
 p\,\Theta_r(\tau)\big/(\Theta_{\phi r}|_1\delta)((\tau+j)/p),
 \qquad 0\le j<p ,
\]
for a matrix $\delta\in\Gamma_0(N)$ with diagonal $(p,p^{-1})$ modulo $N=9$ or $5$. Indeed, for a coset representative $\gamma$ with lower left entry coprime to $p$, we factor $\operatorname{diag}(p,1)\gamma=\delta_j\left(\begin{smallmatrix}1&j\\0&p\end{smallmatrix}\right)$. The operators associated with the $\delta_j$ agree on these forms up to the character already canceled in B.

In B the action is by a sign. In D the same holds if $p\equiv\pm1\bmod5$. If $p\equiv\pm2$, the nontrivial diamond operator interchanges zero and infinity and also the two other cusps. Since the product of their values is $-1$, it takes $t$ to $-1/t$. By the divisors it takes $\Theta$ to $\alpha t\Theta$, and $\alpha^2=1$ because its square acts as $-1$ in weight one. Thus it takes $\Theta_{\phi r}$ to $\pm(t+\phi r/4)\Theta$. In all cases the reciprocal series is a $p$-integral Laurent series with at most a simple pole, since $p\nmid c$ and every nonzero center is a unit.

Summing over $j$ retains the indices divisible by $p$ and contributes another factor $p$. In its expansion in $q$ the trace is congruent to $g$ modulo $p^2$. The inverse substitution in $z_r$ is integral and $z_{\phi r}(p\tau)=z_r(\tau)^p+O(z_r^{p+1})$, since the leading term of $t$ is $\pm q$. Comparing the coefficient of $z_r^p$ gives $0\equiv U_{r,p}-U_{\phi r,1}\bmod p^2$, as required.
\end{proof}

\section{An example with an obstruction in the fifth digit}
For E at $d=48$ the identity modulo $p^2$ reads, for every prime $p\ge5$,
\[
 48 F_0(48)-64\left(\frac6p\right)F_{16}(48)
 +16\left(\frac3p\right)F_{32}(48)\equiv0\pmod{p^2}.
\]
Here $F_r$ denotes the unsigned truncated sum of \S{}9. For $p=239$, $H=0$ and \emph{every} $d=48+239y$ gives divisibility by $239^3$. Exact computation yields
\[
 \frac{\mathcal C(48+239y)}{239^3}\equiv
 125+21y+183y^2=183(y-45)^2\pmod{239}.
\]
The only way to gain the fourth power is $y\equiv45\bmod239$. For every such $y$, $\mathcal C(48+239y)/239^4\equiv38\bmod239$. No lift to the fifth power exists.

\textbf{Certificate.} In the order $1,y,\ldots,y^4$, the coefficients of the quotient by $239^3$ modulo $239^2$ are
\[
 (2515,\ 24877,\ 29819,\ 45888,\ 44454).
\]
We obtain them by expanding each $(48-r+py)^{1-n}$ through degree four, using integer moments computed directly by the formula of \S{}8. Terms of higher degree vanish modulo $p^5$ before division. The derivative at $45$ is zero modulo $239$, so the next digit is independent of the new choice. The script \texttt{certificados.py} reconstructs these integers without the GPU routine.

\section{Experiments and scope}
Both searches ran on an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB of memory. The table separates the admissible classes for all parameters up to $p=1009$ from the search with $d$ fixed up to $p=500\,000$. For B and D the CUDA search was restricted to split primes.
\begin{center}
\begin{tabular}{lrrrr}\toprule
Family&Classes&Fixed $d$&Primes in the fixed-parameter test&Exceptions\\\midrule
E&$76\,630$&$48$&$41\,536$&$7,239,2399$\\
B&$37\,434$&$-4$&$20\,732$&$739$\\
D&$36\,274$&$-4$&$20\,750$&none\\\bottomrule
\end{tabular}
\end{center}
Separately, CPU computations verified $516$ inert classes of B and $548$ of D up to $p=97$, along with $132$ boundary checks, $508$ direct comparisons of the sums and $507$ comparisons of the companion solutions. Formula (9a) agreed with all three CUDA residues at $667$ primes up to $4999$. The check of (6) covered the $7595$ coefficients of the $79$ polynomials for $5\le p\le419$ using the recurrence of \cite{PG02}.

\textbf{Previous results.} Zagier's parametrizations and the methods using modular quotients are earlier results \cite{beu}. At level six, \cite[\S{}4]{hex} contains the three series and quotients modulo $p^2$ from which cancellations follow within their range of validity. It also gives results for the branches at level eight, B and D. Interpolation of the boundary term already appears in \cite{iwa}.

\textbf{Comparison of source terms.} Extension (5) and identity (6) recover a term of the inhomogeneous equation and the homogeneous term separately. The law for three centers (10) uses a Frobenius permutation when the roots do not split. For the equal-mass three-loop banana integral \cite{bkv,PG15,PG16}, the change of variable $x=20-64Z-1/Z$ relates the homogeneous operators, but the amplitude has source terms of exponent $-1/2$, different from those of exponent $-3/2$ in (4). Thus (6) alone does not give a congruence for the amplitude.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935018}{10.5281/zenodo.25935018}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}